\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={A sharp transition at 65 frequencies for zeros of proper subset exponential sums},
pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers L}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Arg}{Arg}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\begin{document}
\title[Zeros of proper subset exponential sums]{A sharp transition at 65 frequencies for zeros\\ of proper subset exponential sums}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fiftieth paper in the series \emph{Complex Geometry of Integers}.}
\begin{abstract}
We determine the largest possible slope of a first-quadrant zero of the exponential sum over the nonempty proper subsets of $n$ positive frequencies. For $3\le n\le64$ the extremal configuration has one vanishing frequency and $n-1$ equal frequencies in the limit. For $n\ge65$ equality holds precisely at equal frequencies and the sharp slope is given by a root of the Cauchy--Liouville--Mirimanoff polynomial. The proof separates the integer branches of a logarithmic equation and uses a monotone argument at an extremum. Distinct prime logarithms in any fixed reduced residue class give the same suprema through simple zeros.
\end{abstract}
\maketitle

\section{The sharp sector}
Take the $65$ primes from $10007$ through $10607$, inclusive, and
let $N$ be their product. The sum over the divisors strictly between
$1$ and $N$,
\[
 G_N(t)=\sum_{\substack{d\mid N\\1<d<N}}d^{\ii t}
       =\prod_{p\mid N}(1+p^{\ii t})-1-N^{\ii t},
\]
has a simple zero at
\[
 t_*\approx 0.1752424375+0.2529270234\,\ii,\qquad
 \frac{\im t_*}{\re t_*}\approx 1.4432977934 .
\]
Deleting \emph{any one} of the $65$ primes puts this slope out of reach.
Even if we choose all $64$ remaining frequencies freely among the
positive real numbers, every first-quadrant zero has slope below
$1.437215$. Theorem~\ref{sharp} gives this uniform bound.
Section~\ref{sec:primes} certifies the zero and explains why
prime logarithms can approach the sharp bound for each length.

For $\lambda_1,\ldots,\lambda_n>0$ put
\begin{equation}\label{sum}
 F_\lambda(t)=\sum_{\varnothing\ne S\subsetneq\{1,\dots,n\}}
       e^{\ii t\sum_{j\in S}\lambda_j}
 =\prod_{j=1}^n(1+e^{\ii\lambda_j t})-1-e^{\ii t\sum_j\lambda_j}.
\end{equation}
For a zero $t=x+\ii y$ with $x,y>0$ write $r=y/x$ and $a_j=x\lambda_j$. Multiplying all frequencies by a positive constant leaves the possible slopes unchanged. Let $R_n$ be the supremum of these slopes over all positive frequency vectors of length $n$, with $R_2=0$ since the two-term sum has only real zeros, if any. There are no zeros on the imaginary axis. Thus $R_n$ describes the largest open sector about the positive imaginary axis free of zeros uniformly in the frequencies.

\newpage
For example, with three frequencies the limiting vector $(0,1,1)$ gives $1+4X+X^2$ for $X=e^{\ii t}$. Its root $-2+\sqrt3$ gives slope $\log(2+\sqrt3)/\pi$. Equal positive frequencies instead give $3X(1+X)$ and only real zeros. In sufficiently large dimension the equal vector itself is extremal.

For $m\ge2$ let $q_m$ denote the root in $(0,0.27)$ of
\begin{equation}\label{qm}
 2(1-q)^m=1+(-q)^m,\qquad \beta_m=-\frac{\log q_m}{\pi}.
\end{equation}
For $n\ge64$ put $\epsilon_n=(8/n)^n$, $X^0=e^{2\pi\ii/n}-1$. Define $X_n$ by
\begin{equation}\label{xn}
 (1+X_n)^n=1+X_n^n,\qquad |X_n-X^0|<\epsilon_n/n,
 \qquad \gamma_n=-\frac{\log|X_n|}{\Arg X_n}.
\end{equation}
Arguments and logarithms are principal throughout, unless a continuous argument is specified.

\begin{thm}\label{sharp}
The numbers $R_n$ increase strictly with $n$ and satisfy
\[
 R_n=\begin{cases}
 \beta_{n-1},&3\le n\le64,\\
 \gamma_n,&n\ge65 .
 \end{cases}
\]
For fixed $n$, order the $a_j$ increasingly. Along any sequence of zeros whose slopes approach $R_n$,
\[
 (a_1,\ldots,a_n)\longrightarrow
 \begin{cases}
 (0,\pi,\ldots,\pi),&3\le n\le64,\\
 (\Arg X_n,\ldots,\Arg X_n),&n\ge65 .
 \end{cases}
\]
Thus the lower range has no maximizing positive vector. In the upper range exactly the equal-frequency vectors attain the bound. Both suprema persist when the frequencies are restricted to distinct logarithms of primes in a fixed reduced residue class, with any finite exclusions.
\end{thm}

The two candidate slopes cross within a narrow range. The following entries are rounded to six decimal places.
\[
 \begin{array}{crrc}
 \toprule
 n&\beta_{n-1}&\gamma_n&\text{maximizing configuration in the closure}\\
 \midrule
 64&1.437215&1.433071&(0,\pi,\ldots,\pi)\\
 65&1.442200&1.443307&(\Arg X_{65},\ldots,\Arg X_{65})\\
 \bottomrule
 \end{array}
\]
The last term of \eqref{sum} matters in both formulas, even though it becomes very small near the second configuration.

\subsection*{Related results}
For a fixed exponential sum, classical strip theorems locate and count zeros after rotation of the variable. See, for instance, Heittokangas and Wen \cite{HW}. Here the frequencies vary, and the constraint is a common slope. The symmetric multiaffine polynomial
\[
 \prod_j(1+z_j)-1-\prod_jz_j
\]
has degree $n-1$. The Grace--Walsh--Szeg\H{o} coincidence theorem in \cite[Theorem 2.3]{BB} gives a diagonal representative for points in a convex circular domain. Our variables must lie on a single logarithmic spiral. Enclosing the spiral in a disk loses that restriction. The diagonal specialization itself is the classical Cauchy--Liouville--Mirimanoff polynomial \cite{Tz}. Our question concerns its competition with genuinely unequal arguments on the spiral. For divisor sums the parameter here is the number of distinct prime factors, whereas the height minimization in \cite{Hao} prescribes a target disk.

\section{Logarithmic branches and extremal angles}
Allow $a_j=0$ for the closure problem, and write $n=m+1$ and $T=\sum_j a_j$. Put
\[
 E(v)=e^{(-r+\ii)v},\quad w(v)=\Log(1+E(v)),\quad
 Q=e^{-\pi r},\quad \rho=\sqrt Q,\quad D=\sqrt{1+r^2}.
\]
The numbers $1+E(v)$ for $v\ge0$ lie in the open right half-plane. A zero is equivalent to
\begin{equation}\label{branch}
 \sum_j w(a_j)=2\pi\ii k+w(T),\qquad k\in\Z .
\end{equation}
We have $T>\pi$. Otherwise every proper subset contributes nonnegative imaginary part, and a singleton contributes strictly unless all angles are $0$ or $\pi$. All zero angles give a positive sum, and a single $\pi$ with all others zero gives $(2^{n-1}-1)(1-Q)>0$.

The function $2(1-q)^m-1-(-q)^m$ decreases strictly on $[0,0.27]$. Its value for $m+1$ at $q_m$ is $-q_m+(-q_m)^m<0$. Starting with $q_2=2-\sqrt3$, this proves existence, uniqueness and strict decrease. We will use
\begin{equation}\label{numbers}
 mq_m<0.70,\quad q_2<0.268,\quad q_3<0.209,\quad q_4<0.159 .
\end{equation}
For $m\ge4$ the first estimate follows by testing $0.70/m$ and using $2e^{-0.70}<1-(0.70/4)^4$. The others follow by substitution. In particular $\beta_2>0.419$ and $\beta_3>0.498$.

For each $n$ the slopes are bounded. Indeed
\[
 L(z)=\re z+r\im z,\qquad \frac{d}{dv}L(E(v))=-D^2e^{-rv}\sin v
\]
give $-Q\le L(E(v))\le1$ for $v\ge0$. Divide the subset sum by $E(a)$, where $a=\min_j a_j$, and apply $L$. One singleton contributes $1$, so $e^{\pi r}\le2^n-3$.

\begin{lem}\label{angle}
At a maximum of $r$ on a fixed branch, if $b=\max_j a_j<T$, the positive angles have equal values modulo $\pi$ under the strictly increasing map
\[
 \chi(v)=v-\Arg(1+E(v))+\Arg(1-E(T-v)),\qquad 0<v<T.
\]
\end{lem}
\begin{proof}
Put $u(v)=E(v)/(1+E(v))$. The derivatives of the residual in \eqref{branch} with respect to the positive coordinates are $(-r+\ii)(u(a_j)-u(T))$. If two were independent over $\R$, the implicit function theorem would allow a small increase in $r$. Factoring out the common nonzero multiplier $(-r+\ii)/(1+E(T))$ leaves complex numbers with continuous argument $\chi(a_j)$. For $v>0$ the derivatives of $\Arg(1\pm E(v))$ are both less than $1/2$, by $\sinh(rv)\pm r\sin v>0$. Consequently $\chi'>0$.
\end{proof}

\section{The branch with zero logarithmic winding}
\begin{prop}\label{zero}
For every $m\ge2$, the largest $r$ on the closed configuration space $a_j\ge0$ with $k=0$ is $\beta_m$. The only maximizing vector up to permutation is $(0,\pi,\ldots,\pi)$.
\end{prop}
The indicated vector satisfies \eqref{branch} by \eqref{qm}. In this section we may assume $r\ge\beta_m$, so $Q\le q_m$.

\subsection{Two estimates after translation}
Write $a=a_1=\min a_j$, $v_j=a_j-a$ and
\[
 g(v)=L\left(\frac{w(a+v)}{E(a)}\right).
\]
Then
\begin{equation}\label{translate}
 g(0)\ge\log2,\qquad g(v)\ge\log(1-Q)\quad(v\ge0).
\end{equation}
For the first inequality integrate $(1+tE(a))^{-1}$ over $0\le t\le1$. After applying $L$ and subtracting $(1+t)^{-1}$, the numerator over the positive denominator $(1+t)|1+tE(a)|^2$ is
\[
 t(1-t)(1-L(E(a)))+2t^2e^{-ra}(\sinh(ra)-r\sin a).
\]
It is nonnegative and is positive for $a,t>0$.

If $v\ge\pi-a/2$, put $u=v-\pi$. The logarithmic series gives
\[
 g(v)=-\sum_{j\ge1}\frac{Q^j}{j}L(E((j-1)a+ju)).
\]
The first argument is at least $-\pi$, and the others are nonnegative. The upper bound $L(E(v))\le1$ extends to $v\ge-\pi$, proving the second estimate on this range. On the remaining interval $[0,\pi-a/2]$,
\[
 g'(v)=-D^2e^{-rv}\frac{\sin v-e^{-r(a+v)}\sin a}{|1+E(a+v)|^2}.
\]
When $\sin a\le0$ this is nonpositive. Otherwise $0<a<\pi$ and at the right endpoint the numerator is positive since $2Q<1$. Concavity of $\log\sin v+rv$ on $(0,\pi)$ shows that the derivative changes at most once from positive to negative on this interval. The minimum lies at an endpoint.

\subsection{Compactness and the smallest coordinate}
A maximum exists. If the least angle tends to infinity along a sequence with convergent slopes, divide \eqref{branch} by $E(a)$ and apply $L$. The limiting lower bound on the left is $1-mQ>0$ by $w(v)=E(v)+O(|E(v)|^2)$, whereas the right tends to zero. Here and below $Q$ in a limiting inequality is evaluated at the limiting slope. If the least angle stays bounded and some angle escapes, the lower bound from \eqref{translate} is
\[
 B_m=\log 2+(m-1)\log(1-Q)>0 ,
\]
since $2(1-Q)^m\ge1+(-Q)^m>1-Q$. The right again tends to zero. These arguments also exclude escape when slopes approach $\beta_m$ from below, since the inequalities used in \eqref{translate} hold for $Q<1/2$.

We claim $b=\max a_j\ge\pi$. For $v>0$, writing $A=e^{-rv}$ gives
\begin{equation}\label{sine}
 \frac{A|\sin v|}{1+A}\le|\im w(v)|\le\frac{A|\sin v|}{1-A}.
\end{equation}
These bounds follow from the sine and tangent of the argument. If $b<\pi$, the left side of \eqref{branch} has positive imaginary part, forcing $T>2\pi$. Then $e^{-rT}\le Q^2$ and $e^{-rT}\le Qe^{-ra_j}$ for every $j$. Since $|\sin T|\le\sum_j|\sin a_j|$ and $Q/(1-Q^2)<1/2$, \eqref{sine} contradicts \eqref{branch}.

Put $U=T-a\ge b$. For each $j>1$, \eqref{translate} gives
\begin{equation}\label{diff}
 g(U)-g(v_j)\ge B_m .
\end{equation}
Since $g(U)\le DQ/(1-Q)<0.40<g(0)$, the least coordinate occurs only once. Moreover $v=b-a$ satisfies
\begin{equation}\label{span}
 v<4.80\quad(m=2),\qquad v<4.99\quad(m\ge3).
\end{equation}
Indeed $B_m\le 2D/(e^{rv}-1)$ by the logarithmic series. At $m=2$, $B_2>0.38$ and the upper bound at $r=0.419$, $v=4.80$ is below $0.336$. At $m\ge3$, $B_m\ge\log(1+Q+Q^2)\ge Q$, whereas the upper bound divided by $Q$ at $r=0.498$, $v=4.99$ is below $0.972$. Both comparisons improve as $r,v$ increase, by logarithmic differentiation.

\subsection{A boundary maximum}
Suppose $a=0$ at a maximum. Now $g'(v)$ has sign $-\sin v$, so $g(T)\le\log(1+Q^2)$ for $T\ge\pi$. Subtracting the other lower bounds in \eqref{translate} gives
\[
 0\le g(a_j)-\log(1-Q)\le\log(1+Q^2)-\log(1+(-Q)^m),\qquad j>1 .
\]
When $m=2$ the right side is zero, giving $a_j=\pi$. When $m\ge3$ it is less than $1.22Q^2$. On $[\pi-1,\pi+1]$ we have $|1+E(v)|\le1$, hence
\[
 g(\pi\pm1)-g(\pi)\ge D^2Qe^{-r}(1-\cos1)>1.22Q^2 .
\]
The last comparison follows at $r=0.498$ and improves thereafter on division by $Q^2$. Beyond $2\pi$ the bound $g(v)\ge\log(1-Q^3)$ gives a gap at least $Q-Q^3$. Thus all positive angles are in $(\pi-1,\pi+1)$.

On the interval spanned by those angles, $|E(v)|<0.345$ and $|E(T-v)|<0.345^2$. Lemma~\ref{angle} applies since there are $m\ge3$ positive angles. The span of $\chi$ is at most
\[
 2+2\arcsin(0.345)+2\arcsin(0.345^2)<\pi,
\]
so all positive angles coincide at $b$. As $b\ge\pi$, the relation $m\im w(b)=\im w(mb)$ and \eqref{sine} force $\sin b=0$. Indeed, with $A=e^{-rb}\le Q$, a nonzero sine would imply $1/(1+A)\le A^{m-1}/(1-A^m)$. Hence $b=\pi$.

\subsection{Exclusion of an interior maximum}
Suppose instead $a>0$. We have $\Arg(1+E(a))<0.65$ by using the bound $a/2$ up to $1.30$ and $\arcsin(e^{-1.30r})$ thereafter. In $\chi(b)-\chi(a)$, the arguments involving $b$ and $U$ contribute at most $\arcsin Q$ each. The term $\Arg(1-E(T-b))$ can be positive only if $T-b\ge\pi$, and then contributes at most $\arcsin Q$. By \eqref{span} and \eqref{numbers},
\[
 \chi(b)-\chi(a)\le b-a+0.65+3\arcsin Q<2\pi .
\]
Lemma~\ref{angle} allows at most two distinct coordinates. By uniqueness of the least one the vector has the form $(a,b,\ldots,b)$ with $a<b$.

Put $A=E(a)$ and $B=E(b)$. The equation and the collinearity of its derivatives with respect to $a,b$ give
\[
 A=F(B)=-\frac{(1+B)^m-1}{(1+B)^m-B^m},\qquad
 p(B)=\frac{BF'(B)}{F(B)}\in\R .
\]
Indeed $|B|\le Q<1/2$ makes the denominator nonzero, and the derivatives of $A-F(B)$ have ratio $-p(B)$ in the order $b,a$.

We show that $\im p(B)/\im B<0$ when $\im B\ne0$. For $m=2$ the ratio is
\[
 \frac{2}{|2+B|^2}-\frac{2}{|1+2B|^2}<0 .
\]
For $m=3$ set $u=|B|^2$, $x=\re B$. Direct expansion gives the ratio
\[
 \frac{6(u-1)(3u^2+16ux+13u+12x^2+16x+3)}
 {|3+3B+B^2|^2\,|1+3B+3B^2|^2}<0
\]
since $|x|<0.209$ gives $13+16x>0$ and $12x^2+16x+3>0.18$.

For $m\ge4$ use $Q<0.159$ and write
\[
 p=p_1+p_2,\qquad
 p_1=\frac{m}{\sum_{j=1}^m(1+B)^j},\qquad
 p_2=\frac{mz^m}{(1+B)(1-z^m)},\qquad z=\frac B{1+B}.
\]
Let $H=|1+B|$, $\phi=\Arg(1+B)$. Then $m|\phi|\le m\arcsin Q<0.72$ and
\[
 \frac{\im(1+B)^j}{\im B}
 =H^{j-1}\frac{\sin(j\phi)}{\sin\phi}\ge0.90j H^{j-1}.
\]
If $H\le1$, we have $H^{m-1}\ge(1-Q)^{m-1}\ge1/2$. Bounding the denominator sum by $m$ gives $-\im p_1/\im B\ge0.225(m+1)$. If $H>1$, use $H^m\le e^{0.70}$ to obtain the bound $0.45(m+1)e^{-1.4}>0.44$. On the vertical segment from $\re B$ to $B$ put $h=0.841$ and $z_*=0.159/h$. Differentiation gives
\[
 \left|\frac{\im p_2}{\im B}\right|\le\sup|p_2'|
 \le\frac{m^2z_*^{m-1}}{h^3(1-z_*^m)^2}
       +\frac{mz_*^m}{h^2(1-z_*^m)}<0.20 .
\]
Both terms decrease from $m=4$. This proves the sign assertion.

Thus $A,B$ are real, and $a,b$ are positive multiples of $\pi$. By \eqref{span} we get $b-a=\pi$, so $B=-QA$ and
\[
 (1+A)(1-QA)^m=1+(-Q)^m A^{m+1}.
\]
The right side differs from $1$ by at most $Q^{2m}|A|<0.006|A|$. For $A>0$ the left side exceeds $1$ by at least $A(1-mQ(1+A))>0.11A$. For $A=-u<0$ it is at most $(1-u)e^{mQu}\le(1-u)/(1-mQu)\le1-(1-mQ)u$. Both are impossible. This completes the proof of Proposition~\ref{zero}.

\section{A supporting line and the finite comparison}
For $r\ge\beta_m$ a negative imaginary part of $w(a_j)$ requires $a_j>\pi$. The negative contributions and the endpoint $w(T)$ have total absolute imaginary part at most $(m+2)Q/(1-Q)<2\pi$ by \eqref{numbers}. Thus $k\ge0$.

For $r\ge0.419$ define $\theta\in(0,\pi)$, $c$ and $f$ by
\begin{equation}\label{support}
 2\sin(\theta/2)=\rho e^{-r\theta/2},\qquad
 c=\frac{r-\tan(\theta/2)}{1+r\tan(\theta/2)},\qquad
 f(v)=\im w(v)-c\re w(v).
\end{equation}
There is exactly one such $\theta$ by monotonicity. We have
\begin{equation}\label{theta}
 0.88\rho<\theta<\rho,\qquad 0<c<r,\qquad
 \theta'=-\frac{\pi+\theta}{r+\cot(\theta/2)} .
\end{equation}
Indeed $\rho<0.518$ and $r\rho\le2/(\pi e)<0.235$. At $\theta=\rho$, use $(1-\rho^2/24)(1+r\rho/2)>1$ to compare the two sides. At $0.88\rho$ use $e^{-0.44r\rho}>0.88$. The derivative follows by implicit differentiation.

\begin{lem}\label{supportlemma}
The maximum of $f$ on $[0,\infty)$ equals $\theta$ and is attained only at $a_*=\pi/2+\theta/2$. For every $v\ge\pi$ we have $|f(v)|<0.78\rho$.
\end{lem}
\begin{proof}
At $a_*$ the identity $1+E(a_*)=e^{\ii\theta}$ gives $f(a_*)=\theta$. The continuous argument
\[
 \arg w'(v)=\arg(-r+\ii)+v-\Arg(1+E(v))
\]
increases strictly through a total angle $\pi$ on $[0,\pi]$ by the derivative estimate in Lemma~\ref{angle}. At $a_*$ the number $(1-\ii c)w'(a_*)$ is real negative. Thus $f$ increases up to $a_*$ and decreases thereafter on that interval. For $v\ge\pi$ the series gives $|f(v)|\le DQ/(1-Q)<0.78\rho$, since $D\rho/(1-Q)$ decreases from a value below $0.78$ at $r=0.419$.
\end{proof}

For $k\ge1$, applying $f$ in \eqref{branch} gives the necessary bound
\begin{equation}\label{necessary}
 2\pi\le n\theta+\frac{DQ}{1-Q}.
\end{equation}
The right side decreases with $r$. At $r=\beta_{n-1}$ put
\[
 B=\frac{\sqrt{q_{n-1}}}{1-q_{n-1}/24},\qquad
 U_n=\frac{2nB}{1+\sqrt{1+2rB}}+\frac{Dq_{n-1}}{1-q_{n-1}} .
\]
Since $\theta(1+r\theta/2)(1-\rho^2/24)\le\rho$, $U_n$ bounds the right side of \eqref{necessary}. The finite comparison is
\begin{equation}\label{finite}
 \max_{3\le n\le64}U_n=U_{64}<6.277365<2\pi .
\end{equation}

Here are reproducible details of the arithmetic. For $m=2,\dots,63$ bisect the integers from $0$ to $27S/100$, $S=10^{14}$, according to the sign of $2(S-j)^m-S^m-(-j)^m$, until consecutive endpoints remain. Divide by $S$ to enclose $q_m$. In the formula for $U_n$ use the upper endpoint for $q_m$ to bound $B$ from above and $r$ from below in the first term, which increases with $B$. In the second term use upper bounds for $D$ and $q_m$. For example, the outward upper bounds for $n=63,64$ are respectively $6.227404$ and $6.277365$. The following loop gives a shorter independent check with rational endpoints and elementary functions evaluated by interval arithmetic.
\begin{quote}\small
For $n=3,\ldots,64$, take $l,h$ to be the endpoints just computed, put $r_-=-\log h/\pi$, $r_+=-\log l/\pi$ and $B_+=\sqrt h/(1-h/24)$. Check
\[
 \frac{2n B_+}{1+\sqrt{1+2r_-B_+}}
 +\frac{\sqrt{1+r_+^2}\,h}{1-h}<
 \begin{cases}6.228& n<64,\\6.277365& n=64.\end{cases}
\]
For a lower bound at $64$ exchange the endpoints and check that the expression exceeds $6.27736$.
\end{quote}
For a rational implementation, bound square roots by integer square roots after scaling the endpoints by $S^2$, rounding out by one unit. Use $\pi=16\arctan(1/5)-4\arctan(1/239)$ with 16 terms and the first omitted term. To evaluate $\log(1/q)$ extract powers of $2$ and for $1\le u\le2$ sum $2\sum_{j=0}^{15} z^{2j+1}/(2j+1)$ with $z=(u-1)/(u+1)$. The positive remainder is at most $2z^{33}/(33(1-z^2))$.

It follows that no positive branch can compete through $n=64$. By continuity the strict exclusion holds in a neighborhood below the respective threshold, as does the negative-branch bound. Proposition~\ref{zero} and its compactness argument give the upper bound and limiting configuration in the lower range.

\section{The diagonal maximum from 65 onwards}
\subsection{Locating the diagonal zero}
For $n\ge64$ put
\[
 a^0=\pi/2+\pi/n,\qquad
 r^0=-\frac{\log(2\sin(\pi/n))}{a^0}.
\]
On the circle $|X-X^0|=\epsilon_n/n$, the linear term in $(1+X)^n-1$ has modulus $\epsilon_n$. Higher terms sum in modulus to at most $\epsilon_n^2$, and $|X|^n\le(7/n)^n$. Rouch\'e's theorem proves existence, uniqueness and simplicity in \eqref{xn}. Since $|X^0|\ge6/n$, we obtain
\begin{equation}\label{near}
 |\Log X_n-\Log X^0|\le\epsilon_n/5,\qquad
 |\gamma_n-r^0|\le n\epsilon_n,\qquad 4n^2\epsilon_n<n^{-22}.
\end{equation}
The second bound uses $r^0<\log n$. For the third, $n^{24}(8/n)^n$ decreases from $n=64$. In particular any $n$ equal positive frequencies realize slope $\gamma_n$ at $a_j=\Arg X_n$.

For real $n\ge65$,
\[
 \frac{d}{dn}\log\big((n-1)e^{-\pi r^0}\big)
 =\frac1{n-1}+\frac{4\log(2\sin(\pi/n))}{(n+2)^2}
   -\frac{2\pi\cot(\pi/n)}{n(n+2)}<0 ,
\]
since $(\pi/n)\cot(\pi/n)>0.998$. Also $(r^0)'>1/(2n)$ by differentiating its formula, so \eqref{near} gives strict increase of $\gamma_n$. At $65$ one has $r^0>1.4432$ and $e^{-\pi r^0}<0.0107349$. The numerical comparisons here follow, for example, by the rational bounds of the preceding section, the alternating sine series through degree nine with its first omitted term and comparison of logarithms. Consequently for $r\ge\gamma_n$, $n\ge65$,
\begin{equation}\label{smallQ}
 r>1.443,\qquad Q<0.010735,\qquad (n-1)Q<64\cdot0.010735 .
\end{equation}
With $m=n-1$,
\[
 \log 2+m\log(1-Q)-\log(1+(-Q)^m)>0.002 .
\]
Indeed $-\log(1-Q)\le Q+Q^2/(2(1-Q))$. Hence $\gamma_n>\beta_m$ by testing at $r=\gamma_n$. Proposition~\ref{zero} and the negative-branch bound leave only $k\ge1$.

\subsection{An interval short enough for collinearity}
We keep the endpoint term $w(T)$ throughout. Since $\theta(r^0)=2\pi/n$, \eqref{theta} and \eqref{near} imply
\[
 n\theta(r)\le n\theta(\gamma_n)\le2\pi+n^{-22}.
\]
By \eqref{smallQ}, $\rho<0.104$, $r\rho<0.151$ and $c>1$. In particular $\theta>0.92\rho$ from \eqref{support}. For $0\le v\le\pi/4$ the argument of $w(v)$ lies between $0$ and $v$, as is seen by integrating $E(v)/(1+tE(v))$ over $0\le t\le1$. Hence $f(v)\le0$ on this interval.

Let $N$ count the angles greater than $\pi/4$. By $T>\pi$,
\[
 2\pi k\le N\theta+\frac{D|E(T)|}{1-|E(T)|}
 \le N\theta+\frac{DQ}{1-Q}<N\theta+0.021 .
\]
Thus $k=1$, $N>0.96n$ and $6<n\theta<n\rho<7$. In particular $D<n$ and $T>0.24n\pi$. The improved endpoint estimate is
\[
 \frac{D|E(T)|}{1-|E(T)|}\le2n(7/n)^{0.48n}<\tfrac12 n^{-14}.
\]
For the last inequality $4n^{15}(7/n)^{12n/25}<1$ holds at $65$ by raising to the 25th power and is decreasing by logarithmic differentiation. Equation~\eqref{branch} now yields
\[
 0\le\sum_{j=1}^n\big(\theta-f(a_j)\big)<n^{-14}.
\]
Each summand is nonnegative. If $a_j\le\pi/4$ or $a_j\ge\pi$, the
small-angle bound and Lemma~\ref{supportlemma} give
$\theta-f(a_j)>0.14\rho>0.84/n>n^{-14}$, a contradiction. Thus
\begin{equation}\label{interval}
 \pi/4<a_j<\pi\quad\text{for every }j.
\end{equation}

A maximum among the solutions with $r\ge\gamma_n$ exists by the diagonal example, the global slope bound and compactness of the closed interval in \eqref{interval} with its endpoints included. At a maximum $T-a_j>\pi$, and $\chi$ from Lemma~\ref{angle} has span at most
\[
 \frac{3\pi}{4}+2\arcsin\sqrt{\rho}+2\arcsin Q
 \le\frac{3\pi}{4}+2\arcsin(0.33)+2\arcsin(0.010735)<\pi .
\]
The angles thus coincide. Write $z=E(a_j)$ for their common value. As $k=1$,
\[
 1+z=e^{2\pi\ii/n}\exp\!\left(\frac{\Log(1+z^n)}{n}\right),
 \qquad |z-X^0|\le2|z|^n/n .
\]
We have $|z|\le\sqrt\rho<0.33$ by \eqref{interval}, hence $n|z|\le2\pi+2(0.33)^n<7$. Using the displayed bound once more gives $|z-X^0|<\epsilon_n/n$. Thus $z=X_n$ and $a_j=\Arg X_n$.

For fixed $n$ all strict preliminary estimates giving \eqref{interval} persist sufficiently close below $\gamma_n$. In particular the strict upper bound on $n\theta(\gamma_n)$ has slack by \eqref{near}. Every sequence approaching the maximum therefore has compact closure after dropping finitely many terms, and its only possible limit is the diagonal configuration above. Finally $\gamma_{65}>\beta_{64}>\beta_{63}$, which joins the two strictly increasing ranges.

\section{Distinct primes and winding numbers}\label{sec:primes}
\subsection*{The opening example}
Let $G=G_N$ for the product of primes in the opening example.
Put $L=\log N$, $\delta=10^{-26}$ and
\[
 \begin{aligned}
 z_0={}&0.175242437513540325969464541489484\\
       &{}+0.25292702337723755351967443344052\,\ii .
 \end{aligned}
\]
Throughout the disk $|t-z_0|\le\delta$ the imaginary part is positive.
Each of the $2^{65}-2$ summands has modulus at most one, and its
frequency is at most $L$. Thus $|G''(t)|\le M=(2^{65}-2)L^2$.
Evaluating the product and its derivative by interval arithmetic
at $z_0$ gives
\[
 |G(z_0)|+\tfrac12 M\delta^2
       <6.66\cdot10^{-28}<5.80\cdot10^{-25}<\delta |G'(z_0)|.
\]
On the boundary the left side bounds the difference between $G(t)$ and
$G'(z_0)(t-z_0)$. Rouch\'e's theorem gives exactly one zero in the disk,
counted with multiplicity. Its slope satisfies
\[
 1.44329779342229721 < \frac{\im t_*}{\re t_*} < 1.44329779342229723 .
\]

\subsection*{Sharpness for prime logarithms}
Fix a reduced residue class and a positive multiplier $c_0$. Take $\lambda_j=c_0\log p_j$ for distinct primes in that class, outside any given finite set. The prime number theorem in arithmetic progressions supplies arbitrarily many eligible primes in $[P,2P]$ for large $P$. With $L=c_0\log P$, set $t=z/L$. For $3\le n\le64$ keep one eligible prime fixed and take the other $m$ from that interval. Then $F_\lambda(z/L)$ converges locally uniformly to
\[
 2(1+e^{\ii z})^m-1-e^{\ii mz}.
\]
The point $\pi-\ii\log q_m$ is a simple zero by strict negativity of the derivative in \eqref{qm}. For $n\ge65$ take all primes in the interval. The limit is $(1+e^{\ii z})^n-1-e^{\ii nz}$ with simple zero $\Arg X_n-\ii\log|X_n|$. In both cases Rouch\'e's theorem provides simple zeros approaching the claimed slope. Distinct frequencies cannot attain it. This proves Theorem~\ref{sharp}, including sharpness in every neighborhood of the origin.

For $c_0=1$ and $N=\prod_jp_j$ the function in \eqref{sum} is $\sigma_{\ii t}(N)-1-N^{\ii t}$, where $\sigma_s(N)=\sum_{d\mid N}d^s$. One may also take $c_0=2$ and $p_j\equiv1\bmod4$. The next consequence uses only the functions in \eqref{sum}.

\newpage
\begin{cor}\label{wind}
For each $n\ge3$ there is a based loop on which every prime-logarithm sum of lengths $2,\ldots,n-1$ has winding number zero, while a sum of length $n$ has winding number one. The latter winding can be measured relative to a sum of the same length on a disjoint prime set.
\end{cor}
\begin{proof}
Choose a simple zero $t_*$ of a length-$n$ sum with slope strictly between $R_{n-1}$ and $R_n$. A small disk there misses the zeros of every shorter sum by the sector bound. For a disjoint reference choose $n-1$ new primes. Writing $P=\prod_{j<n}(1+e^{\ii\lambda_jt_*})$ and $Z=\prod_{j<n}e^{\ii\lambda_jt_*}$, the last variable $u$ gives $(P-1)+(P-Z)u$. These coefficients cannot both vanish since $|Z|<1$. Different last primes give distinct moduli, so a reference nonzero at $t_*$ exists.

Shrink the disk to avoid all other zeros of the chosen sum and all zeros of the reference. The union of zero sets over the countable family is countable. Choose a radius missing it on the circumference and a polygonal access path from zero avoiding it, possible by choosing an intermediate vertex outside countably many lines. Traverse the circle positively and return along the reverse access path. The argument principle gives the stated windings. This separates this loop from the constant loop. It gives no reconstruction claim for arbitrary loops.
\end{proof}

\section*{Reproducibility}
The ancillary directory \texttt{anc/} includes the programs, the table of
rational bounds and the run log \texttt{verification.txt}.
With Python 3.10 or later and \texttt{python-flint} 0.9.0 installed, run
\texttt{python3 -B anc/run.py} from the extracted source directory.
The script \texttt{example65.py} verifies the disk and slope bounds in
Section~\ref{sec:primes} at 256-bit precision. The other scripts
reproduce the $62$ enclosures for $3\le n\le64$, check the transition
estimates and verify the cubic identity.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the example of the 65 primes from 10007 through 10607 to illustrate the change in the sharp bound.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof review, verification programs, computations and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}